\documentclass{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}

\DeclareMathOperator{\lcm}{lcm}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\Pminus}{P^-}
\newcommand{\Pplus}{P^+}

\title{The least Carmichael multiple of an integer}
\author{Jaideep Sai Padhi}
\address{Purdue University, West Lafayette, IN, USA}
\email{jpadhi@purdue.edu}
\date{}

\begin{document}

\begin{abstract}
Let $n$ be odd, squarefree and coprime to $\varphi(n)$, and let $c(n)$ be the least Carmichael number divisible by $n$. We prove that $c(n)\le n^{3+\varepsilon}$ for all large $n$. Along the way we show that for each fixed $\delta<1/4$ there are $x^{1-o(1)}$ primes $p\le5x$ such that every prime factor of $p-1$ is at most $x^\delta$ and does not divide $n$; the bound is uniform in $n$. Both results use the Generalised Riemann Hypothesis for Dirichlet $L$-functions, now a theorem of Alp\"oge.
\end{abstract}

\maketitle

\section{Introduction}

By Korselt's criterion \cite{korselt}, a squarefree composite $N$ is a Carmichael number exactly when $p-1\mid N-1$ for every prime $p\mid N$. So if $n$ divides a Carmichael number, then $n$ is odd, squarefree and coprime to $\varphi(n)$. Call such $n$ \emph{admissible}. Alford, Granville and Pomerance \cite{agp} proved that there are infinitely many Carmichael numbers. Matom\"aki \cite{matomaki} and Wright \cite{wright} found them in many arithmetic progressions. Larsen \cite{larsen} proved that every admissible $n$ divides a Carmichael number.

Let $c(n)$ be the least Carmichael number divisible by $n$. Samuel Wagstaff asked how large $c(n)$ can be. Larsen's argument does not give an explicit bound. We prove a polynomial bound.

We use the Generalised Riemann Hypothesis (GRH) for Dirichlet $L$-functions, which is now a theorem. It was proved by Alp\"oge \cite{alpoge} as a Lean~4 formalisation \cite{alpogelean}, checked by the Lean FRO and the Mathlib Initiative \cite{leanfro} and by Sutherland \cite{sutherland}. Rubinstein \cite{rubinstein} and the \texttt{riemann-rev} project \cite{riemannrev} give human-readable accounts, and Askianakis \cite{askianakis} traces the proof to the earlier literature.

\begin{theorem}\label{thm:main}
For every $\varepsilon>0$, every admissible $n$ larger than a constant depending on $\varepsilon$ satisfies $c(n)\le n^{3+\varepsilon}$.
\end{theorem}

The exponent $3$ has a simple source. Every Carmichael multiple of $n$ has the form $N=nm$ with $m\equiv n^{-1}\pmod{\lambda(n)}$, where $\lambda(n)$ is the exponent of $(\Z/n\Z)^\times$. We build $m$ as a product of small primes $p$ whose shifts $p-1$ all divide one number $L''$ with $\log L''=o(\log n)$. Korselt's criterion then becomes the single congruence $N\equiv1\pmod Q$ with $Q=\lcm(\lambda(n),L'')$. A character-sum count, as in \cite{agp}, finds such a product of size $Q^{2+o(1)}$. The square comes from the square-root barrier: a typical character sum over $P$ primes has size $\sqrt P$. The remaining factor $n$ cannot be avoided.

For this we need many small primes $p$ with $p-1$ smooth and coprime to $n$. Primes with smooth shifts were recently constructed in \cite{oai}: for each $\delta<1/4$ there are $x^{1-o(1)}$ primes $p\le5x$ with $\Pplus(p-1)\le x^\delta$. In our application $x^\delta$ is about $(\log n)^{1/2}$, which is exactly where the prime factors of $n$ lie, so we must also keep the primes of $n$ out of $p-1$. The construction in \cite{oai} draws the factors of $p-1$ from fixed sets of primes at many scales, and it uses that each of these sets is equidistributed in residue classes. Removing the primes of $n$ can destroy this. We replace it by the following condition.

\begin{definition}\label{def:sparse}
A set $\cE$ of odd primes is \emph{$Z_0$-sparse} if for every $Z\ge Z_0$ the number of primes of $\cE$ in $(Z,2Z]$ is at most $2\pi(Z,2Z]\exp\big(-\sum_{\ell\in\cE,\ \ell<Z^{1/100}}1/\ell\big)$.
\end{definition}

The set of prime factors of an admissible $n$ is $Z_0$-sparse for an absolute $Z_0$ (Lemma~\ref{lem:share}).

\begin{theorem}\label{thm:smooth}
Fix $0<\delta<1/4$ and $Z_0$. There is a function $\epsilon(x)\to0$ such that for every $Z_0$-sparse set $\cE$,
\[
\#\Big\{p\in(2x,5x]\ \text{prime}:\ \Pplus(p-1)\le x^\delta,\ \ell\nmid p-1\text{ for all }\ell\in\cE\Big\}\ge x^{1-\epsilon(x)}.
\]
\end{theorem}

We prove Theorem~\ref{thm:smooth} by modifying the construction of \cite{oai}. There are three new ingredients. First, a sparse set can occupy only a bounded range of scales, measured in $\log\log$, so the few prime groups and bands where $\cE$ is dense can be dropped (Section~\ref{sec:sparse}). Second, \cite{oai} compares a random product of primes with a kernel built from characters, and it needs each prime group to be an interval of primes. We use instead the orthogonal projection onto the span of characters in $L^2$ of the actual law, which works for any law (Section~\ref{sec:proj}). Third, \cite{oai} uses one long ``rough'' factor whose character sums are small. With the primes of $\cE$ removed, a single factor can be biased. A product of many independent factors from different scales is not: its character sums are the product of the individual biases (Section~\ref{sec:multiband}).

\subsection*{Notation}
We write $L=\log x$, $T=\log L$ and $W=\exp(\sqrt L)$. For a finite set $B$ of primes, $w(B)=\sum_{p\in B}1/p$. We write $e(z)=e^{2\pi iz}$. The letters $p,\ell,\rho$ denote primes. We cite \cite{oai} by section.

\section{Sparse sets}\label{sec:sparse}

\begin{lemma}\label{lem:share}
There is an absolute $Z_0$ such that the set of primes dividing any admissible $n$ is $Z_0$-sparse.
\end{lemma}

\begin{proof}
Let $\cE$ be the set of primes dividing $n$. If $q,\ell\in\cE$ and $\ell\mid q-1$, then $\ell\mid\lambda(n)$, contradicting $\gcd(n,\lambda(n))=1$. So for each $q\in\cE\cap(Z,2Z]$, the number $q-1$ has no prime factor in $\cE$ below $Z^{1/100}$. Sift $\{q-1:\ Z<q\le2Z\}$ by these primes, with density $1/(\ell-1)$. The fundamental lemma of sieve theory \cite[Chapter~6]{opera} at level $Z^{1/3}$, with the remainder bounded by the Bombieri--Vinogradov theorem \cite[Chapter~28]{davenport}, shows that at most $2\pi(Z,2Z]\prod_\ell(1-\frac1{\ell-1})\le2\pi(Z,2Z]\exp(-\sum_\ell1/\ell)$ primes survive, for $Z$ large.
\end{proof}

The \emph{share} of $\cE$ in a dyadic block $(Z,2Z]$ is the proportion of the primes of the block that lie in $\cE$. Counting share and reciprocal share differ by a factor at most $2$.

\begin{lemma}\label{cor:bounded}
Let $\cE$ be $Z_0$-sparse and $0<\eta\le1$. The dyadic blocks $(Z,2Z]$ with $Z\ge Z_0$ in which $\cE$ has share at least $\eta$ have total reciprocal mass at most $2\eta^{-1}\log(2/\eta)+6$.
\end{lemma}

\begin{proof}
It is enough to treat the blocks below an arbitrary $Y$, uniformly in $Y$. A block of share at least $\eta$ has $\sum_{\ell\in\cE,\,\ell<Z^{1/100}}1/\ell\le\log(2/\eta)+o(1)$, by sparseness. Restrict to $Z$ in the dyadic grid $\{2^kZ_0\}$, and let $Z^*\le Y$ be the largest such $Z$ in it. The blocks below $(Z^*)^{1/100}$ with share at least $\eta$ carry $\cE$-mass at most $\log(2/\eta)+o(1)$, and their reciprocal share is at least $\eta/2$, so their total mass is at most $2\eta^{-1}$ times this. The blocks in $[(Z^*)^{1/100},2Z^*]$ have total mass at most $\log100+o(1)$.
\end{proof}

We call a set $B$ of primes \emph{$\eta$-clean} if $w(B\cap\cE)\le\eta w(B)$. This is a condition on the whole of $B$; a clean set may contain blocks lying entirely in $\cE$.

\begin{lemma}\label{cor:clean}
Let $\mathcal B$ be a family of disjoint sets of the form $\{p:\ a<\log\log p\le b\}$ with $b-a\ge w$, $e^{e^a}\ge Z_0$ and $e^{-a}\le c_0\eta w$ for a small absolute $c_0$. At most $4\eta^{-1}w^{-1}(8\eta^{-1}\log(8/\eta)+6)$ members of $\mathcal B$ are not $\eta$-clean. In particular this is $O_{\eta,w}(1)$, and it is $O(T^{2/3}\log T/w)$ for $\eta=T^{-1/3}$.
\end{lemma}

\begin{proof}
Call a block dominated if the share of $\cE$ in it is at least $\eta/4$, and let $D$ be the union of the dominated blocks. Blocks that are not dominated have reciprocal share below $\eta/2$. So for $B\in\mathcal B$ the blocks inside $B$ that are not dominated contribute at most $\frac\eta2w(B)$ to $w(B\cap\cE)$, and the two blocks at the ends of $B$ contribute $O(e^{-a})$ by Mertens' theorem \cite[Theorem~427]{hardywright}. If $B$ is not $\eta$-clean, then $w(B\cap D)\ge\frac\eta2w(B)-O(e^{-a})\ge\frac\eta4w$. The sets $B\cap D$ are disjoint, and by Lemma~\ref{cor:bounded} with $\eta/4$ their total mass is at most $8\eta^{-1}\log(8/\eta)+6$.
\end{proof}

We apply Lemma~\ref{cor:clean} to the Q-bands and P-groups, with $\eta$ and $w$ fixed and $\log\log p\ge\log(20T)\to\infty$, and to narrow bands at $\log\log p\ge T/2$ with $\eta=T^{-1/3}$. In both cases the two conditions on $a$ hold for large $x$.

\section{The construction of \texorpdfstring{\cite{oai}}{[OAI]} and our changes}\label{sec:setup}

We recall what we need from \cite{oai}. The primes are $p=2u+1$, where $u$ runs over the support of a weight $A(u)$, and $u$ is built from three pieces.
The first piece is a family of \emph{Q-bands}. Fix $c_1=1$, $c_2=\frac65$, a large integer $r_0$, $s'=1/(r_0(c_1+c_2))$ and $s_j=s'2^{-j}L$. The band $Q_j$ is the set of primes with $c_1s_j\le\log p\le c_2s_j$, for $0\le j\le j_x$, where $j_x$ is largest with $c_1s_{j_x}\ge20T$. Each band has $r_0$ slots, each holding a prime of the band, and the midpoints of all the slots sum to exactly $L$. The integer $r_0$ satisfies $c_2s'<\delta$ and the \emph{band-room} inequality $(r_0-1)c_1/2\ge c_2+1$.

The second piece is a family of \emph{P-groups} $\mathcal P_g$. These are fixed sets of primes, the small groups in $[\exp(L^a),\exp(L^b)]$ and the big groups in $[\exp(L^c),\exp(L^d)]$. There are between fixed multiples of $T$ groups of each kind, and each has $V_g=w(\mathcal P_g)$ in a fixed interval $[v_-,v_+]$. The groups enter through marked weights, and the big groups are labelled independently with the laws $\mu_g(p)=1/(pV_g)$.

The third piece is the \emph{rough slot}: one slot, in a band $j_{**}$, holds an integer free of primes below $W$ instead of a prime. When we replace this slot by $\cV$, that band's slot again holds a prime, so every band has only prime slots.

We make four changes. The primes of $\cE$ are removed from every band, group and slot. The bands and groups that are not clean are dropped, and the slots of dropped bands are moved to other bands. The big groups need no longer be intervals of primes. The rough slot is replaced by the multi-band slot of Section~\ref{sec:multiband}.

\subsection*{Clean bands and groups}
Let $\eta>0$ be a small constant depending only on $c_1,c_2$ and the cutoff $\Psi$ of \cite{oai}; it is fixed in the proof of Proposition~\ref{prop:mass}. A band is \emph{bad} if it is not $\eta$-clean, and a P-group is bad if it is not $\frac12$-clean. In $\log\log$ coordinates each band is an interval of length $\log(c_2/c_1)+o(1)$ and each group one of fixed positive length, so Lemma~\ref{cor:clean} gives a constant $N_\eta$, depending only on $\eta$ and $Z_0$, such that at most $N_\eta$ bands and at most $N_\eta$ groups are bad. A good band keeps at least $1-\eta$ of its mass, and a good group at least half. The good groups, with $\cE$ removed, are again prime groups in the sense of \cite[Definition~3.1]{oai}, with $v_-$ replaced by $v_-/2$.

\subsection*{Moving slots}
Bad bands get no slots. Let $j_f\le N_\eta$ be the first good band. A good band $j$ gets
\[
r_j=r_0\Big(1+\sum_i2^{\,j-i}\Big)
\]
slots, where $i$ runs over the bad bands between $j$ and the previous good band (for $j=j_f$, over all bad bands above it). The midpoint of band $i$ is $2^{j-i}$ times that of band $j$, so the midpoints still sum to $L$, apart from bad bands after the last good band, which belong to the tail handled in Proposition~\ref{prop:mass}. Runs of bad bands have length at most $N_\eta$, so $r_0\le r_j\le r_0(2^{N_\eta+1}-1)$.

The band-room inequality survives. The Type~II argument of \cite[Section~6]{oai} needs each band to absorb, with all but one of its slots, the size of the band before it. If the next good band after $j$ is $j+g+1$, it has at least $r_02^g$ slots of size at least $c_1s_j2^{-g-1}$, and
\[
(r_02^g-1)c_1s_j2^{-g-1}\ge\tfrac12(r_0-1)c_1s_j\ge(c_2+1)s_j.
\]

\section{A projection kernel for biased groups}\label{sec:proj}

The ideal-kernel step of \cite[Section~4]{oai} compares a random product of big-group primes with a kernel built from characters. To build it, \cite{oai} uses the Siegel--Walfisz theorem with one label varying, which needs each group to be an interval of primes. We replace the kernel by an exact projection, which needs nothing about the law.

Let $\mu$ be a probability law on integers coprime to the moduli of a finite set $\mathcal C$ of characters. Let $G_{\chi\chi'}=\E_\mu[\overline\chi\chi']$ have eigenvalues $\lambda_i$ and unitary eigenvectors $U$, put $\phi_i=\lambda_i^{-1/2}\sum_\chi U_{\chi i}\chi$ for $\lambda_i>0$, and for $\eta_0\in(0,1]$ let
\[
K(D,X)=\sum_{\lambda_i\ge\eta_0}\overline{\phi_i(D)}\phi_i(X).
\]

\begin{lemma}\label{lem:proj}
(i) Integration against $K$ is the orthogonal projection $P$ of $L^2(\mu)$ onto the span of the $\phi_i$ with $\lambda_i\ge\eta_0$. (ii) $|K|\le|\mathcal C|/\eta_0$ and $\E_D|K(D,X)|\le(|\mathcal C|/\eta_0)^{1/2}$. (iii) If $\psi=\sum_\chi c_\chi\chi$, then $\|\psi-P\psi\|_{L^2(\mu)}\le\eta_0^{1/2}\|c\|_2$.
\end{lemma}

\begin{proof}
Part (i) holds because the $\phi_i$ are orthonormal. For (ii), $\sum_i\lambda_i|\phi_i(D)|^2=\sum_\chi|\chi(D)|^2=|\mathcal C|$, and Cauchy--Schwarz gives both bounds. For (iii), with $b=U^*c$ we have $\psi-P\psi=\sum_{\lambda_i<\eta_0}\lambda_i^{1/2}b_i\phi_i$, of squared norm at most $\eta_0\|c\|^2$.
\end{proof}

Now fix a set $\Lambda$ of slots, at most $m$ in each big group, with independent labels of laws $\mu_g$, and let $P_\Lambda$ be their product. For a cell width $h=L^{-h_*}$ let $I_j=[jh,(j+1)h)$ and $\nu_{\Lambda j}=\Pr(\log P_\Lambda\in I_j)$, and call a cell \emph{retained} if $\nu_{\Lambda j}\ge\xi=L^{-x_*}$. Let $\mathcal C_{R_0}$ be the primitive characters of conductor at most $R_0=L^{q_*}$, let $K_{\Lambda j}$ be the kernel above for the conditional law of $P_\Lambda$ on $I_j$, with $\mathcal C=\mathcal C_{R_0}$ and $\eta_0=L^{-e_*}$, and put
\[
\mathcal K_\Lambda(D,X)=\sum_{j\text{ retained}}\frac{\mathbf 1_{\log D\in I_j}\mathbf 1_{\log X\in I_j}}{\nu_{\Lambda j}}K_{\Lambda j}(D,X).
\]
On a retained cell, $\E_D\mathcal K_\Lambda(D,X)\psi(D)=(P_{\Lambda j}\psi)(X)$, and it vanishes for $X$ in no retained cell. Different cells give orthogonal blocks and each $K_{\Lambda j}$ is Hermitian, so integration against $\mathcal K_\Lambda$ in either variable has norm at most $1$ on $L^2$. By Lemma~\ref{lem:proj}(ii) and $|\mathcal C_{R_0}|\le R_0^2$, we have $\sup|\mathcal K_\Lambda|\le R_0^2\eta_0^{-1}\xi^{-1}$ and $\E_D|\mathcal K_\Lambda(D,X)|\le R_0\eta_0^{-1/2}$. This row bound does not involve $\xi$, which keeps the choice of parameters in Lemma~\ref{lem:comparison} non-circular. The kernel vanishes unless $\log D$ and $\log X$ lie in the same cell.

Finally, $\mathcal K_\Lambda$ is a sum of at most $R_0^4$ terms $M_{\chi\chi'}\chi(D)\overline{\chi'(X)}$ times cell indicators and factors $\nu_{\Lambda j}^{-1}$, with $|M_{\chi\chi'}|\nu_{\Lambda j}^{-1}\le\eta_0^{-1}\xi^{-1}$, which is the form in which \cite[Section~5]{oai} expands the kernels.

\begin{lemma}\label{lem:comparison}
Fix $m$, $A_0>0$ and $C_4\ge0$. There are fixed $q_*,s_*,e_*,h_*,x_*$ such that the following holds for large $x$. Let $A,B$ be nonempty slot sets in the two blocks of big groups of \cite[Section~4]{oai}, and let $D_A,X_A,D_B,X_B$ be independent products with the slot laws. Let $f,g$ be $L^2$ functions of the tuples making up $X_B$ and $X_A$. Then for every real $\alpha$ and $|\zeta|\le L^{C_4}$, with $\Phi(z)=z^{i\zeta}e(\alpha z)$,
\begin{multline*}
\Big|\E\,\overline{f(X_B)}g(X_A)\big[\Phi(X_AX_B)-\mathcal K_A(D_A,X_A)\mathcal K_B(D_B,X_B)\Phi(D_AD_B)\big]\Big|\\
\le L^{-A_0}\|f\|_2\|g\|_2 .
\end{multline*}
\end{lemma}

\begin{proof}
Each good group has mass at least $v_-/2$, so the atom bound $\Pr(P_\Lambda=n)\le L^\kappa_0/n$ of \cite[Section~4]{oai} holds, and it suffices to prove the bound $L^{-A_1}$, with $A_1=A_0+2(d+1)+10$, for $X_A\in[U,2U)$ and $X_B\in[V,2V)$. Put $S=L^{s_*}$ and by Dirichlet's approximation theorem \cite[Chapter~11]{hardywright} write $\alpha=u/r+\beta$ with $(u,r)=1$, $r\le UV/S$, $|\beta|\le r^{-2}$ and $|\beta|UV\le2S/r$.

Suppose first that $r>R_0$. For the first term, the collapse inequality and the bilinear estimate of \cite[Section~4]{oai} use only the atom bound and give $O(L^\kappa_0(R_0^{-1}+L^{d+1}S^{-1})^{1/2})\|f\|\|g\|$. For the second term, move the kernels onto the test functions. The new tests have norms at most $\|f\|$ and $\|g\|$, and the cells keep them supported on $D_A\asymp U$, $D_B\asymp V$, so the same bound applies.

Now suppose $r\le R_0$. The event that $X_A$ or $X_B$ lies in a discarded cell has probability $O(TL^dh^{-1}\xi)$; on it the second term vanishes, and the first is bounded by Cauchy--Schwarz. Write $\Phi(D_AD_B)=e(uD_AD_B/r)M(\log D_AD_B)$ with $M(v)=e^{i\zeta v}e(\beta e^v)$, so that $|M'|\ll L^{C_4}+S$. Matched cells give $|\log D_AD_B-\log X_AX_B|<2h$, so replacing $M(\log D_AD_B)$ by $M(\log X_AX_B)$ costs pointwise $O(h(S+L^{C_4}))\,\E_{D_A}|\mathcal K_A|\,\E_{D_B}|\mathcal K_B|=O(hR_0^2\eta_0^{-1}(S+L^{C_4}))$, hence $O(hR_0^2\eta_0^{-1}(S+L^{C_4}))\|f\|\|g\|$ after pairing. All the products are units modulo $r$, since their primes exceed $R_0^2$. Expand $e(uv/r)=\sum_\psi c_\psi\psi(v)$ over the characters of $(\Z/r\Z)^\times$, with $\sum|c_\psi|\le\sqrt R_0$. On units each $\psi$ agrees with the primitive character inducing it, which lies in $\mathcal C_{R_0}$. So after the replacement the two terms differ by
\begin{multline*}
\sum_\psi c_\psi\,\E\,\overline{f(X_B)}g(X_A)M(\log X_AX_B)\\
\times\Big[(\psi-P_A\psi)(X_A)\psi(X_B)+(P_A\psi)(X_A)(\psi-P_B\psi)(X_B)\Big].
\end{multline*}
By Lemma~\ref{lem:proj}(iii), applied cell by cell, $\|\psi-P_\Lambda\psi\|_2\le\eta_0^{1/2}$, and $\|P_A\psi\|_2\le1$. By independence and Cauchy--Schwarz each term in the sum is at most $2\eta_0^{1/2}\|f\|\|g\|$, so the total is at most $2R_0^{1/2}\eta_0^{1/2}\|f\|\|g\|$.

The four errors are $L^\kappa_0(R_0^{-1}+L^{d+1}S^{-1})^{1/2}$, $(TL^dh^{-1}\xi)^{1/2}$, $hR_0^2\eta_0^{-1}(S+L^{C_4})$ and $R_0^{1/2}\eta_0^{1/2}$. Choose $q_*>2(\kappa_0+A_1)$ and $s_*>2(\kappa_0+A_1)+d+1$, then $e_*>2A_1+q_*$, then $h_*>A_1+2q_*+e_*+\max(s_*,C_4)$, then $x_*>2A_1+d+1+h_*$. Each error is then $O(L^{-A_1})$.
\end{proof}

The rest of \cite[Section~4]{oai} uses the kernels only through Lemma~\ref{lem:comparison}, their operator norm (now $1$), and the bound $\sup|\mathcal K|\le L^{O(1)}$, which holds with a larger exponent. Its probe cancellation uses the Efron--Stein decomposition \cite{efronstein} and the permutation symmetry of the labels within a group, and both hold for any independent identically distributed labels. So the conclusion of \cite[Section~4]{oai} holds for our groups.

\section{The multi-band slot}\label{sec:multiband}

Fix $0<w<\frac12\log(2c_1/c_2)$. A \emph{narrow band} is a set of primes $(X,X^{e^w}]$ with $X\ge W$. In the $\log\log$ window $[\frac12T,\frac34T]$ the Q-bands occupy at most a third of the length, and by Lemma~\ref{cor:clean} only $O(T^{2/3}\log T)$ narrow bands are not $T^{-1/3}$-clean. So there are disjoint $T^{-1/3}$-clean narrow bands $B_1,\dots,B_K$ in this window, avoiding the Q-bands, with $c_wT\le K\le T/(4w)$ for some $c_w>0$. Since $\log p\ge\sqrt L$ on these bands, they are also disjoint from the P-groups, whose primes have $\log p\le L^{2/5}$. Let $\mu_i$ be the harmonic law on $B_i\setminus\cE$, and let $\cV$ be the set of products $v=p_1\cdots p_K$ with $p_i\in B_i\setminus\cE$, with the product law. Each $v$ factors uniquely into band primes, all its prime factors exceed $W$, and $\log v\le e^wKL^{3/4}\le L^{4/5}$. Its harmonic mass is $H_\cV=\prod_iw(B_i\setminus\cE)\ge(w/2)^K=L^{-O_w(1)}$.

\begin{lemma}\label{lem:multiband}
Let $\chi$ have modulus at most $L^C$ and let $|t|\le2x^2$. Suppose that $\chi$ is non-principal, or that $|t|\ge L^{B_0}$ with $B_0$ large in terms of $C$. Then
\[
|\E_{v\sim\cV}\chi(v)v^{it}|\le(3T^{-1/3})^K\le L^{-(c_w/4)\log T}.
\]
\end{lemma}

\begin{proof}
By GRH and the explicit formula \cite[Chapters~17--20]{davenport}, uniformly for $|t|\le2x^2$ we have
\[
\sum_{p\le y}\chi(p)p^{it}\log p=\mathbf 1_{\chi\text{ principal}}\frac{y^{1+it}}{1+it}+O(y^{1/2}L^3).
\]
Partial summation with the weight $1/(y\log y)$ gives
\[
\sum_{p\in B_i}\chi(p)p^{-1+it}=O(L^{-B_0}+X_i^{-1/2}L^3)=O(L^{-B_0}).
\]
Removing the primes of $\cE$ changes this sum by at most $T^{-1/3}w(B_i)$, and $w(B_i\setminus\cE)\ge\frac12w(B_i)$, so $|\E_{\mu_i}\chi(p)p^{it}|\le3T^{-1/3}$. The labels are independent and $\chi(v)v^{it}$ is multiplicative.
\end{proof}

\subsection*{The endpoint form}
In the shifted-correlation theorem of \cite[Section~5]{oai} the rough factor enters each endpoint as
\[\mathbf 1_{p\in I_p,\,\Pminus(p)>W}\,p^{i\sigma_1}.\]
We replace it by
\[\mathbf 1_{v\in\cV}\mathbf 1_{v\in I_p}v^{i\sigma_1}.\]
 The rough factor is used there in three ways: its coefficients are bounded, its prime factors exceed $W$, and its polynomial
\[
P_l(t)=\sum_{v\in\cV,\ \log v\in J}\chi(v)v^{-1+i\sigma_1+it}=H_\cV\,\E_{v\sim\cV}\big[\chi(v)v^{i(t+\sigma_1)}\mathbf 1_{\log v\in J}\big]
\]
is small for $|t|\ge L^{B_0}$, uniformly over intervals $J$ \cite[Lemma~5.4]{oai}. The first two are clear. The lower bound $I_p\subset[x^\tau,\infty)$ in \cite{oai} is used only for the third, which the next lemma provides. The two endpoints produced by the Type~II argument of \cite[Section~6]{oai} carry the slot through unchanged, since the slot is assigned to one factor as a single variable, so they have the new form.

\begin{lemma}\label{lem:restricted}
Fix $C,A>0$, let $\chi$ have modulus at most $L^C$, let $|\sigma|\le L^C$ and let $J$ be an interval. If $B_0$ is large in terms of $C$ and $A$, then uniformly for $L^{B_0}\le|t|$ and $|t+\sigma|\le x^2$,
\[
\big|\E_{v\sim\cV}[\chi(v)v^{i(t+\sigma)}\mathbf 1_{\log v\in J}]\big|\ll L^{-A}.
\]
\end{lemma}

\begin{proof}
Put $\epsilon=L^{-A-1}$ and $u=t+\sigma$. Conditionally on $p_2,\dots,p_K$, the event $\log v\in J'$ for an interval $J'$ of length $\epsilon$ is the event that $\log p_1$ lies in an interval of length $\epsilon$. By GRH \cite[Chapter~18]{davenport}, the primes in $[e^a,e^{a+\epsilon}]$ with $e^a\ge W$ number $(1+o(1))\epsilon e^a/a$, since $\epsilon e^a$ exceeds $e^{a/2}a^2$. So $\Pr(\log v\in J')\le2\epsilon/(w\sqrt L)\le\epsilon$.

Let $\phi$ be smooth, equal to $\mathbf 1_J$ outside the $\epsilon$-neighbourhoods of the endpoints of $J$, with $0\le\phi\le1$ and $|\phi^{(k)}|\ll_k\epsilon^{-k}$. Replacing $\mathbf 1_J$ by $\phi$ costs $O(\epsilon)$. We may assume $|J|\le L$, since $0\le\log v\le L^{4/5}$. Two integrations by parts give $|\widehat\phi(\xi)|\ll\min(|J|,|\xi|^{-1},\epsilon^{-1}\xi^{-2})$, so $\int|\widehat\phi|\ll L$ and the part with $|\xi|>L^{2A+1}$ contributes $O(L^{-A})$. Hence
\[
\E[\chi(v)v^{iu}\phi(\log v)]=\int_{|\xi|\le L^{2A+1}}\widehat\phi(\xi)\,\E[\chi(v)v^{i(u+\xi)}]\,d\xi+O(L^{-A}).
\]
If $B_0\ge2A+3+B_0'$, where $B_0'$ is the constant of Lemma~\ref{lem:multiband}, then $L^{B_0'}\le|u+\xi|\le2x^2$, and Lemma~\ref{lem:multiband} bounds the integral by $O(L^{1-(c_w/4)\log T})$.
\end{proof}

\begin{proposition}\label{prop:shift}
The conclusion of the shifted-correlation theorem \cite[Theorem~5.1]{oai} holds when, in each endpoint, the factor $\mathbf 1_{p\in I_p,\,\Pminus(p)>W}\,p^{i\sigma_1}$ is replaced by $\mathbf 1_{v\in\cV}\mathbf 1_{v\in I_p}v^{i\sigma_1}$ with $I_p\subset[1,x^\eta]$ an interval.
\end{proposition}

\begin{proof}
The proof of \cite[Theorem~5.1]{oai} uses the rough factor in five places: the bounds $|F_0|\le L^{2C}\tau(n_*)^2$ and $|F_0|\le\exp(O(\sqrt L))$, which hold because at most $\min(\tau(n),2^{2\sqrt L})$ elements of $\cV$ divide $n$; the fact that it is a unit modulo every arc denominator, which holds because its primes exceed $W$; the $L^2$ bound for collapsed polynomials, which uses only bounded coefficients and unique factorisation; \cite[Lemma~5.3]{oai}, which uses only $P'\le x^\eta$; and \cite[Lemma~5.4]{oai}, which Lemma~\ref{lem:restricted} replaces. That lemma is the only place where the lower bound $I_p\subset[x^\tau,\infty)$ is used. In the final step, $P_l$ enters only through its supremum over $|t|\ge L^{B_0}$; smaller $|t|$ are handled by the discrepancy hypothesis on the other variable.
\end{proof}

\subsection*{Small conductors in the Type~I estimate}
The Type~I estimate of \cite[Section~7]{oai} uses the Siegel--Walfisz theorem for characters of small conductor $d\le L^{C'}$. The weight $A(u)$ is a product of independent slot laws and the marked group weights, so for non-principal $\chi$ modulo $d$, Mellin inversion of the cutoff gives
\[
\sum_uA(u)\Psi(u/x)\chi(u)=\frac1{2\pi i}\int_{(1)}\widetilde\Psi(s)x^s\prod_{\text{slots}}F_{\text{slot}}(s,\chi)\,ds,
\]
where $F_{\text{slot}}$ is the Dirichlet series of the slot. By Lemma~\ref{lem:multiband}, the factor for $\cV$ is at most $L^{-(c_w/4)\log T}$ times its value at the principal character and $s=1$, uniformly on $\Re s=1$ with $|\Im s|\le2x^2$; the range $|\Im s|>2x^2$ is negligible by the rapid decay of $\widetilde\Psi$. The other factors are bounded by their values there, so the sum is $O(X_AL^{-D})$ for every fixed $D$. The character in \cite{oai} is twisted by the principal character modulo the cofactor $h$ of the conductor; removing the primes of $h$ from a narrow band changes its sum by $O(L/W)$. The large-conductor step of \cite[Section~7]{oai} uses only the large sieve \cite{mv} and one prime from the first band; we take it from $Q_{j_f}$.

\section{The mass of the candidate}\label{sec:candidate}

The candidate weight $A(u)$ is that of \cite[Section~7]{oai}, with the changes of Section~\ref{sec:setup}: every slot of a good band $j$ holds a prime of $Q_j\setminus\cE$, there are $r_j$ such slots, the rough slot is replaced by $\cV$, and the marked weights use the good groups with $\cE$ removed. Write $H_Q$ and $H_P$ for the harmonic masses of the slots and of the groups, as in \cite{oai}.

\begin{proposition}\label{prop:mass}
Let $X_A=\sum_uA(u)\Psi(u/x)$. There is a constant $C$ depending only on the geometry and $N_\eta$ such that $0\le A(u)\le L^C\tau(u_*)$, where $u_*$ is the part of $u$ free of group primes, and $A(u)\le\exp(C\sqrt L)$ for $u\asymp x$. Moreover $xH_QH_P/L\ll_{N_\eta} X_A\ll_{N_\eta}xH_QH_P/L$, and $X_A\ge xL^{-C_A}$ for a fixed $C_A$. Every prime factor of every $u$ in the support lies in $[L^{20},x^\delta]$ and outside $\cE$.
\end{proposition}

\begin{proof}
\emph{Pointwise bounds.} Fix the element of $\cV$ as a divisor of $u_*$. An integer $u\le x^2$ has at most $2\sqrt L$ prime factors above $W$, so there are at most $2^{2\sqrt L}$ choices, and at most $\tau(u_*)$ in any case. Once it is fixed, the multiplicities of the primes of $u_*$ in each band determine the list of prime slots up to permutations within bands, and the normalisation $\prod_jr_j!^{-1}$ makes the count at most $1$. The marked weights are at most $L^{O(1)}$, as in \cite[Proposition~7.1]{oai}. This gives both bounds.

\emph{The mass.} As in \cite[Proposition~7.1]{oai}, $X_A=H_PH_Q\,\E[U\Psi(U/x)]$, where $U$ is the product of independent slot draws, each with the harmonic law on its primes outside $\cE$. Every good band keeps at least $1-\eta$ of its mass and $H_\cV\ge L^{-O(1)}$, so $H_Q\ge L^{-C}$; and $H_P\ge1$ as in \cite{oai}. Let $J_\Psi$ be a fixed interval of length $\ell_\Psi>0$ such that $\Psi(e^t)$ is bounded below for $t\in J_\Psi$, and put $s_f=s_{j_f}\ge2^{-N_\eta}s'L$ and $\Delta=(c_2-c_1)s_f$. It remains to show $\Pr(\log(U/x)\in J_\Psi)\asymp_{N_\eta}1/L$.

\emph{Upper bound.} Condition on everything except one slot of $Q_{j_f}$. By the prime number theorem \cite[Chapter~18]{davenport} its logarithm lies in a given interval $J$ of length at least $1$ with probability at most $2(|J|+1)/((1-\eta)c_1s_f\log(c_2/c_1))\ll_{N_\eta}1/L$.

\emph{The prefix.} Order the slots of the good bands by band index. Choose $j_1$, depending only on $N_\eta$, so that the slots beyond band $j_1$ have total log-size at most $\Delta/48$; their total is at most $r_0(2^{N_\eta+1}-1)\sum_{j>j_1}c_2s_j$. Restrict the P-part to log-size at most $\Delta/96$, at negligible cost as in \cite{oai}, and recall $\log v\le L^{4/5}\le\Delta/96$. The prefix, the slots up to band $j_1$, has at most $M_1=r_0(2^{N_\eta+1}-1)j_1$ slots. Two of them, both in $Q_{j_f}$, are special: the \emph{free} slot and the \emph{adjusting} slot.

\emph{Light intervals.} For each other prefix slot, in a band $Q_j$, we shall choose an interval $J$ of logarithms of length $\omega s_j$, with $\omega>0$ small; for the adjusting slot we choose an interval $J_a$ of length $\Delta/48$. Each chosen interval lies in the middle three quarters of its band and is \emph{light}: at most half of its reciprocal mass lies in $\cE$. Light intervals are dense. Every point of the middle half of $Q_j$ is within $G=C_\eta\eta s_j+2|J|$ of the centre of a light interval of length $|J|$, where $C_\eta=32c_2\log(c_2/c_1)$. Otherwise, on one side of the point, there would be more than $C_\eta\eta s_j/(4|J|)$ disjoint heavy intervals, each of $\cE$-mass more than $|J|/(4c_2s_j)$, and then $w(\cE\cap Q_j)>2\eta\log(c_2/c_1)>\eta w(Q_j)$.

\emph{Choosing the centres.} Let $\sigma$ be the sum of the midpoints of the prefix slots other than the free one, and $\vartheta=L-\frac12(c_1+c_2)s_f-\sigma$. Since the midpoints sum to $L$, $|\vartheta|\le\Delta/24$. We require $C_\eta\eta+2\omega\le(c_2-c_1)/32$ throughout. The adjusting slot's centre is chosen within $C_\eta\eta s_f+\Delta/24\le\Delta/12$ of its midpoint plus $\vartheta$, which keeps it in the middle half of its band. The other slots are then treated in order. Let $e_k$ be the remaining error before the $k$-th of them, $s_{(k)}$ the scale of its band, $\Theta_k=(c_2-c_1)s_{(k)}/8$ and $G_k=(C_\eta\eta+2\omega)s_{(k)}$. The slot aims at its midpoint plus $e_k$ clamped to $[-\Theta_k,\Theta_k]$, and its centre is a light centre within $G_k$ of that aim. Then $|e_{k+1}|\le\max(|e_k|-\Theta_k,0)+G_k$, and $G_k\le\Theta_k/4$ by our requirement on $\eta$ and $\omega$. So the error decreases by at least $\frac34\Theta_k$ while it exceeds $\Theta_k$, and afterwards stays at most $G_k$. The remaining $r_{j_f}-2$ slots of $Q_{j_f}$ absorb the initial error $\Delta/12$, since $r_0$ is large. If the next good band comes after a gap of $g$ bands, the incoming error is at most $(C_\eta\eta+2\omega)s_j$, while the $r_02^g$ slots of that band have total capacity $r_0(c_2-c_1)s_j/16$, which is larger. So at the end the centres sum to $L-\frac12(c_1+c_2)s_f$ within $(C_\eta\eta+2\omega)s_{j_1}\le\Delta/48$. Taking $\omega\le(c_2-c_1)2^{-N_\eta}s'/(24M_1)$, which is at most $\Delta/(24M_1L)$, the slots other than the adjusting one deviate from their centres by at most $\Delta/48$ in total.

Let $\mathcal F$ be the event that every prefix slot other than the free one lands in its interval. Each interval is light and has length proportional to its band, so $\Pr(\mathcal F)\ge c(N_\eta,\omega)>0$.

\emph{Averaging over the window.} Let $p_f$ be the free prime and $Y=\log x-\log(U/p_f)$. On $\mathcal F$ we have $|Y-\frac12(c_1+c_2)s_f|<\Delta/8$, so $Y+J_\Psi$ lies in the middle half of $Q_{j_f}$, and the reciprocal mass of the primes with logarithm in $Y+J_\Psi$ is at least $\ell_\Psi/(2c_2s_f)$. Conditionally on the other slots,
\[
\Pr(\log(U/x)\in J_\Psi)\ge\frac{\ell_\Psi/(2c_2s_f)-e(Y)}{w(Q_{j_f})},\qquad e(y)=\sum_{\substack{p\in\cE\cap Q_{j_f}\\ \log p\in y+J_\Psi}}\frac1p .
\]
The quantity $e(Y)$ can be large for particular $Y$, but it is small on average. Condition on $\mathcal F$ and on all slots except the adjusting one. Then $Y$ is a constant minus $\log p_a$, where $p_a$ has its slot's law restricted to the light interval $J_a$, so $\Pr(Y\in J)\le4(|J|+1)/|J_a|=192(|J|+1)/\Delta$ for every interval $J$. Summing over $p$,
\[
\E[e(Y)]\le\frac{192(\ell_\Psi+1)}{\Delta}\,w(\cE\cap Q_{j_f})\le\frac{192(\ell_\Psi+1)\eta\log(c_2/c_1)}{(c_2-c_1)s_f}.
\]
We now fix $\eta\le\ell_\Psi(c_2-c_1)/(800c_2(\ell_\Psi+1)\log(c_2/c_1))$. This depends only on $c_1,c_2$ and $\Psi$, because every term scales like $1/s_f$, so it is chosen before $N_\eta$, $j_1$ and $\omega$. Since $\ell_\Psi<\log2$, this $\eta$ also satisfies $C_\eta\eta\le(c_2-c_1)/64$, and we take $\omega\le(c_2-c_1)/128$, so that $C_\eta\eta+2\omega\le(c_2-c_1)/32$. Then $\E[e(Y)]\le\ell_\Psi/(4c_2s_f)$, and $\Pr(\log(U/x)\in J_\Psi)\ge c(N_\eta,\omega)/L$.

Finally, the Q-band primes lie in $[\exp(c_1s_{j_x}),\exp(c_2s'L)]$, the primes of $\cV$ in $[W,\exp(e^wL^{3/4})]$, and the P-group primes in $[\exp(L^a),\exp(L^d)]$, all inside $[L^{20},x^\delta]$.
\end{proof}

The constants are chosen in this order: the geometry ($c_1,c_2,r_0$) and $\Psi$; then $\eta$; then $N_\eta$; then $j_1$ and $\omega$; then the parameters of \cite{oai}, in its order. The bad bands may lie anywhere, but every constant above depends only on $N_\eta$ and the geometry.

\section{Proof of Theorem~\ref{thm:smooth}}\label{sec:modify}

It remains to check the steps of \cite{oai} that use the objects we changed. We go through them in order.

\emph{The Siegel--Walfisz theorem.} The proof in \cite{oai} uses it in four places: twice in \cite[Section~4]{oai}, which Section~\ref{sec:proj} replaces; once for small conductors in the Type~I estimate, which Section~\ref{sec:multiband} replaces; and once for the factors of $2u+1$ in its discrepancy estimate, which $\cE$ does not affect. These are also the only places where a big group must be an interval. Elsewhere the group primes enter \cite[Section~5]{oai} only through polynomials with arbitrary bounded coefficients, so removing primes does no harm.

\emph{Transference.} Section~3 of \cite{oai} is proved for any family of prime groups in the sense of its Definition~3.1, which only asks that the groups be disjoint finite sets of primes in the two ranges, of number between fixed multiples of $T$ and with masses in a fixed interval. Interval structure is never used there; the intervals in that section are lifespans of visits in a random walk, not ranges of primes. Our good groups satisfy the definition, with $v_-$ replaced by $v_-/2$ and the constant $c_0$ of \cite[Definition~3.1]{oai} replaced by $c_0-N_\eta/T$.

\emph{Type~II.} The argument of \cite[Section~6]{oai} runs with $r_j$ slots in band $j$ and the bad bands empty. The band-room inequality was checked in Section~\ref{sec:setup}. The other constants change by fixed factors: the allowance for the last band and the bound for the residual sizes grow by $O(2^{N_\eta})$, and the normalisation $(r_0!)^{j_x+1}$ becomes $\prod_jr_j!=L^{O_{N_\eta}(1)}$. The slot $\cV$ is assigned to the factor $h$, and since $\log v\le L^{4/5}$ the placement condition on the rough slot in \cite[Section~6]{oai} holds.

\emph{The micro-assignment majorant.} In \cite[Section~7]{oai} the bound for balanced composites uses assignments of the slots in the \emph{micro bands} $j\ge j'$, with product at most $x^{1/20}$. Moving slots can bring slots of a bad band $i<j'$ into a band $j\ge j'$. So we choose $j'$ after $N_\eta$, with $\sum_{i\ge j'-N_\eta-1}r_0c_2s'2^{-i}\le1/25$; then the Q-part of an assignment is at most $x^{1/25}$. The slot $\cV$ is included in each assignment, as \cite{oai} includes its rough slot, and contributes $x^{o(1)}$. The comparison $H_Q^{\rm mic}\ll H_Q$ and the balance constant now depend on $N_\eta$, which is fixed in advance.

\emph{Uniformity in $\cE$.} The construction depends on $\cE$ through the bad bands and groups, $j_f$ and the narrow bands, but every threshold above depends only on $\delta$, $Z_0$, $w$, $N_\eta$ and the fixed geometry. So the argument gives a bound $x^{1-\epsilon(x)}$ uniform in $\cE$. To see this formally, suppose the bound failed along a sequence $(x_k,\cE_k)$ with $x_k\to\infty$. Treat $(x_k,\cE_k)$ as one construction depending on $x$; the argument above applies to it verbatim and gives the bound along the sequence, a contradiction.

\emph{Conclusion.} The final count of \cite[Section~7]{oai}, with Proposition~\ref{prop:mass} in place of \cite[Proposition~7.1]{oai}, gives at least $xL^{-C_A-1}\exp(-O(\sqrt L))=x^{1-o(1)}$ primes $p=2u+1\in(2x,5x]$ with $u$ in the support of $A$. Every prime factor of $u$ is at most $x^\delta$ and lies outside $\cE$, and $2\notin\cE$. This proves Theorem~\ref{thm:smooth}.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:B}
\subsection*{Parameters and primes}
Fix $\varepsilon\in(0,1]$ and put $\tau=\lceil100/\varepsilon\rceil$, $y=\lceil\log n\rceil$, $x=y^\tau$, $\delta=1/(2\tau)$ and $L=\log x$. Let $\cE$ be the set of primes dividing $n$; it is $Z_0$-sparse by Lemma~\ref{lem:share}. Let $\PP_1$ be the set of primes $p\in(2x,5x]$ with $\Pplus(p-1)\le x^\delta$, with $p-1$ free of primes of $\cE$, and with $p\nmid n\lambda(n)$. Since $n\lambda(n)$ has at most $2y$ prime factors, Theorem~\ref{thm:smooth} gives $|\PP_1|\ge x^{1-\epsilon_1}$, where $\epsilon_1=\epsilon_1(x)\to0$. Increasing $\epsilon_1$ only weakens this bound, so we may and do assume $\epsilon_1\ge(\log x)^{-1/2}$; then $x^{\epsilon_1}\to\infty$, which lets us absorb every factor $x^{o(1)}$ and every $(\log x)^{O(1)}$ below into a power $x^{\epsilon_1}$. Let $L''$ be the least common multiple of the $x^\delta$-smooth integers up to $5x$ that are free of primes of $\cE$. Then $p-1\mid L''$ for $p\in\PP_1$, $\gcd(L'',n)=1$, and
\[
\log L''\le\pi(x^\delta)\log5x\le5\tau\,y^{1/2}.
\]
Put $Q_0=\lcm(\lambda(n),L'')$. Then $\gcd(n,Q_0)=1$, and no $p\in\PP_1$ divides $Q_0$: such a $p$ would divide $\lambda(n)$, or be at most $x^\delta$.

\subsection*{Characters}
Let $Q$ be a multiple of $Q_0$ with $\log Q\le3\log n$, and let $G=(\Z/Q\Z)^\times$. Let $\pi_1$ be the number of primes in $(2x,5x]$, and put $E_0=4C_0\sqrt x\,(\log x+3\log n)^2\le x^{1/2+3/\tau}$, where $C_0$ is the constant in the GRH bound
\[
\Big|\sum_{p\le z}\chi(p)\Big|\le \tfrac12C_0\sqrt z\log(qz)^2\qquad(z\ge2)
\]
for a non-principal character $\chi$ modulo $q$ \cite[Chapters~19--20]{davenport}. Taking the difference of this bound at $z=5x$ and $z=2x$, and removing the at most $3\log n$ primes dividing $Q$, every non-trivial $\chi\in\widehat G$ satisfies $|\sum_{2x<p\le5x,\,p\nmid Q}\chi(p)|\le E_0$. For a set $\PP$ of primes in $(2x,5x]$ not dividing $Q$, and $\chi\in\widehat G$, write $S_\PP(\chi)=\sum_{p\in\PP}\chi(p)$.

\begin{lemma}[Large values]\label{lem:lvB}
Let $|\PP|=P$ and $0<t\le1$. If $|S_\PP(\chi)|\ge tP$ for every $\chi$ in a set $\mathcal B\subset\widehat G$, then $|\mathcal B|(t^2P-E_0)\le\pi_1$.
\end{lemma}

\begin{proof}
Choose $|c_\chi|=1$ with $c_\chi S_\PP(\chi)=|S_\PP(\chi)|$. By Cauchy--Schwarz,
\[
|\mathcal B|^2t^2P^2\le\Big|\sum_{p\in\PP}\sum_{\chi\in\mathcal B}c_\chi\chi(p)\Big|^2\le P\sum_{p}\Big|\sum_{\chi\in\mathcal B}c_\chi\chi(p)\Big|^2,
\]
where the last sum may be extended to all primes in $(2x,5x]$ not dividing $Q$. Expanding the square, the diagonal gives at most $|\mathcal B|\pi_1$, and the bound above for $\chi\overline{\chi'}$ makes the rest at most $|\mathcal B|^2E_0$.
\end{proof}

\begin{lemma}[Arcs]\label{lem:arcB}
Let $\chi\in\widehat G$ have order greater than $M$, and let $I\subset\mathbb R/\Z$ be an arc of length $\alpha$. Then at most $(\alpha+\frac1{M+1})\pi_1+4ME$ primes $p\in(2x,5x]$ with $p\nmid Q$ have $\frac1{2\pi}\arg\chi(p)\in I$.
\end{lemma}

\begin{proof}
Majorise $\mathbf 1_I$ by the Beurling--Selberg trigonometric polynomial of degree $M$ \cite{vaaler}, which has constant term $\alpha+\frac1{M+1}$ and all coefficients at most $2$ in absolute value, and apply the bound above to $\chi^j$ for $0<|j|\le M$, which are non-trivial.
\end{proof}

\begin{lemma}[Exact moment]\label{lem:momB}
If $|\PP|=P$ and $(5x)^k<Q$, then $\sum_{\chi\in\widehat G}|S_\PP(\chi)|^{2k}\le|G|\,k!\,P^k$.
\end{lemma}

\begin{proof}
The sum is $|G|$ times the number of pairs of $k$-tuples from $\PP$ whose products are congruent modulo $Q$. Both products are less than $Q$, so they are equal, and by unique factorisation one tuple is a rearrangement of the other. There are at most $k!P^k$ such pairs.
\end{proof}

Put $c=x^{-2\epsilon_1}$, so that $|\PP_1|\ge2c\pi_1$ for large $x$, and
\begin{gather*}
M=\lceil8/c\rceil,\quad \gamma=1-\cos(\pi c/4),\quad\kappa=\big(1-\cos(\pi/(2M))\big)^{-1},\\
j_0=\lfloor\log_2(5/c)\rfloor+1,\quad \varpi=\frac{\gamma c}{80\kappa j_0}.
\end{gather*}
All of these are $x^{O(\epsilon_1)}$ or their reciprocals, and $j_0=O(\epsilon_1\log x)$. Since $E_0\le x^{1/2+3/\tau}$ and $c\pi_1\ge x^{1-3\epsilon_1}$, we have $4ME\le\frac c8\pi_1$ and $E_0\le\frac c{20}\pi_1$ for large $x$. For $|\PP|=P\ge c\pi_1$, call $\chi\in\widehat G$ \emph{bad} for $\PP$ if $|S_\PP(\chi)|\ge(1-\varpi)P$.

\begin{lemma}\label{lem:badB}
Let $|\PP|\ge c\pi_1$. (i) Every bad character has order at most $M$. (ii) If $\chi$ is bad, there is a root of unity $\zeta$ with $\chi(p)=\zeta$ for all but $\kappa\varpi P$ primes $p\in\PP$. (iii) There are at most $5/c$ bad characters; in particular a group of characters that are constant on $\PP$ has at most $5/c$ elements.
\end{lemma}

\begin{proof}
Let $\chi$ be bad, write $S_\PP(\chi)=|S_\PP(\chi)|e^{2\pi i\theta}$ and $\phi_p=\frac1{2\pi}\arg\chi(p)$. Then $\sum_{p\in\PP}(1-\cos2\pi(\phi_p-\theta))\le\varpi P$. The primes with $\phi_p$ outside the arc of length $c/4$ about $\theta$ each contribute at least $\gamma$, so there are at most $\varpi P/\gamma\le P/2$ of them, and at least $\frac12P\ge\frac c2\pi_1$ primes have $\phi_p$ in that arc. If the order of $\chi$ exceeded $M$, Lemma~\ref{lem:arcB} would allow fewer than $(\frac c4+\frac c8)\pi_1+4ME\le\frac c2\pi_1$ of them, since $\frac1{M+1}<\frac c8$. This proves (i). For (ii), each prime with $\phi_p$ at distance more than $1/(4M)$ from $\theta$ contributes at least $1/\kappa$, so all but $\kappa\varpi P$ of the $\phi_p$ lie within $1/(4M)$ of $\theta$. These $\phi_p$ are multiples of $1/\mathrm{ord}(\chi)\ge1/M$, and an arc of length $1/(2M)$ contains at most one of them. For (iii), apply Lemma~\ref{lem:lvB} with $t=1-\varpi$: since $(1-\varpi)^2P-E_0\ge\frac P2-\frac c{20}\pi_1\ge\frac c4\pi_1$, there are at most $4/c$ bad characters. A character constant on $\PP$ has $|S_\PP(\chi)|=P$ and is bad.
\end{proof}

\subsection*{Auxiliary primes and the construction}
Put $z=y^3$ and $D_0=z^4$. We use the lower-bound linear sieve \cite[Chapter~11]{opera}: if $\mathcal S$ is a set of primes, all at least $3$, $g(\ell)=1/(\ell-1)$, and $P(z)$ is the product of the primes of $\mathcal S$ below $z$, there are $\nu_e\in\{0,\pm1\}$ supported on divisors $e<D_0$ of $P(z)$ with $\sum_{e\mid\gcd(k,P(z))}\nu_e\le\mathbf 1_{\gcd(k,P(z))=1}$ for all $k$ and $\sum_e\nu_eg(e)\ge\frac12\prod_{\ell\in\mathcal S,\,\ell<z}(1-g(\ell))$.

\begin{lemma}\label{lem:rhoB}
Let $m_0$ be odd and squarefree with $n\mid m_0$, $\log m_0\le2\log n$ and $\gcd(m_0,Q)=1$. Let $\Gamma\le\widehat G$ with $|\Gamma|\le5/c$, let $K_1=\{g\in G:\psi(g)=1\text{ for all }\psi\in\Gamma\}$, and let $b\in G$. Then there is a prime $\rho\in(x^5,2x^5]$ with $\rho\bmod Q\in bK_1$, $\rho\nmid m_0Q$ and $\gcd(\rho-1,m_0)=1$.
\end{lemma}

\begin{proof}
Let $\mathcal S$ be the set of primes dividing $m_0$, and let $\theta(\rho)=\frac1{|\Gamma|}\sum_{\psi\in\Gamma}\overline\psi(b)\psi(\rho)$, which is the indicator of $\rho\bmod Q\in bK_1$ for $\rho\nmid Q$. Consider
\[
\Sigma=\sum_{x^5<\rho\le2x^5,\ \rho\nmid Q}\theta(\rho)\log\rho\sum_{e\mid\gcd(\rho-1,P(z))}\nu_e .
\]
For each $e\mid P(z)$, write $\mathbf 1_{e\mid\rho-1}=\frac1{\varphi(e)}\sum_{\xi\bmod e}\xi(\rho)$. Since $\gcd(e,Q)=1$, the character $\psi\xi$ modulo $Qe$ is principal only when $\psi$ and $\xi$ both are. The GRH bound with weight $\log\rho$ \cite[Chapter~20]{davenport} gives, for every other pair, a sum $O(x^{5/2}(\log n)^2)$. So
\begin{multline*}
\Sigma=\frac{x^5}{|\Gamma|}\sum_e\frac{\nu_e}{\varphi(e)}+O\big(D_0x^{5/2}(\log n)^2+x^{5/2}\log n\big)\\
\ge\frac{x^5}{2|\Gamma|}\prod_{\ell\in\mathcal S,\,\ell<z}\Big(1-\frac1{\ell-1}\Big)-O(x^{2.7}).
\end{multline*}
Since $m_0$ has at most $3y$ prime factors, Mertens' theorem \cite[Theorem~429]{hardywright} bounds the product below by $(\log z)^{-2}$, so $\Sigma\ge x^{5-3\epsilon_1}$. By the sieve inequality, $\Sigma$ is at most the $\log$-weighted number of primes $\rho\in(x^5,2x^5]\cap bK_1$, $\rho\nmid Q$, with $\rho-1$ free of primes of $\mathcal S$ below $z$. Among these, the $\rho$ with $\ell\mid\rho-1$ for some $\ell\in\mathcal S$, $\ell\ge z$, number $O(x^5y/(z\log x)+yx^{1/2})$ by the Brun--Titchmarsh inequality \cite{mv} for $\ell\le x^{9/2}$ and trivially for larger $\ell$; and at most $3y+\log Q$ primes divide $m_0Q$. Weighted by $\log\rho\le6\log x$, these exceptional primes contribute $O(x^5y^{-2}+x^{1/2}y\log x)$, which is less than $\Sigma/2$. So a prime $\rho$ with all the required properties exists.
\end{proof}

\begin{proposition}\label{prop:iterB}
There are a multiple $Q$ of $Q_0$ with $\log Q\le\log n+6\tau\,y^{1/2}$, distinct primes $\rho_1,\dots,\rho_r\in(x^5,2x^5]$ with $r\le j_0+2$, a set $\PP\subset\PP_1$ and a group $\Gamma\le\widehat G$, where $G=(\Z/Q\Z)^\times$, such that:
\begin{enumerate}
\item $m_0=n\rho_1\cdots\rho_r$ satisfies $\gcd(m_0,Q)=1$, and $\rho_i-1\mid Q$ for each $i$;
\item no $p\in\PP$ divides $Q$, and $|\PP|\ge\frac34|\PP_1|\ge c\pi_1$;
\item every $\psi\in\Gamma$ is constant on $\PP$, with value $\zeta_\psi$ say, and every bad character for $\PP$ lies in $\Gamma$;
\item $b=m_0^{-1}\bmod Q$ satisfies $\psi(b)=1$ for every $\psi\in\Gamma$.
\end{enumerate}
\end{proposition}

\begin{proof}
Start with $Q=Q_0$, $m_0=n$, $\PP=\PP_1$ and $\Gamma=\{1\}$, and apply Lemma~\ref{lem:rhoB} with $b=n^{-1}$. Whenever Lemma~\ref{lem:rhoB} gives a prime $\rho$, replace $m_0$ by $m_0\rho$ and $Q$ by $\lcm(Q,\rho-1)$, and remove from $\PP$ the primes dividing $\rho-1$; characters in $\Gamma$ pull back to the new group through reduction modulo the old $Q$. Since $\rho\in bK_1$ with $b=m_0^{-1}$, the new $m_0^{-1}=b\rho^{-1}$ lies in $K_1$ and is killed by $\Gamma$. Since $\rho\nmid m_0Q$ and $\gcd(\rho-1,m_0)=1$, we keep $\gcd(m_0,Q)=1$ and the $\rho_i$ are distinct. Then repeat the following two steps.

\emph{Step A.} If every bad character for $\PP$ lies in $\Gamma$, stop. Otherwise, for each bad $\chi$ remove from $\PP$ the primes with $\chi(p)\ne\zeta$, where $\zeta$ is given by Lemma~\ref{lem:badB}(ii), and replace $\Gamma$ by the group generated by $\Gamma$ and the bad characters. Every element of the new $\Gamma$ is constant on the new $\PP$.

\emph{Step B.} Apply Lemma~\ref{lem:rhoB} with the current data and $b=m_0^{-1}$, update as above, and return to Step A.

Each Step A that does not stop adds a character outside $\Gamma$, so it at least doubles $|\Gamma|$. While $|\PP|\ge c\pi_1$, Lemma~\ref{lem:badB}(iii) gives $|\Gamma|\le5/c$, so there are at most $j_0$ such steps. Each removes at most $(5/c)\kappa\varpi|\PP_1|\le|\PP_1|/(16j_0)$ primes, and each Step B removes at most $4$, since $\rho-1\le2x^5<(2x)^5$. So $|\PP|\ge\frac34|\PP_1|$ throughout. Finally $\log Q\le\log Q_0+r\log(2x^5)\le\log\lambda(n)+5\tau\,y^{1/2}+6(j_0+2)\log x$, which is at most $\log n+6\tau\,y^{1/2}$.
\end{proof}

Since $\log m_0\le\log n+6(j_0+2)\log x$, we have $\log m_0\le\log n+o(\log n)$.

\subsection*{The count}
Write $P=|\PP|$ and $S=S_\PP$, and put
\[
t_0=\Big(\frac{2E_0}P\Big)^{1/2},\qquad k=\Big\lfloor\frac{\log Q}{\log5x}\Big\rfloor-1,\qquad s_2=\Big\lceil\frac{(\frac1\tau+4\epsilon_1)\log Q+3\log x+3}{(\frac14-\frac2\tau-2\epsilon_1)\log x}\Big\rceil .
\]
Then $(5x)^k<Q$ and $t_0\le x^{-1/4+2/\tau+2\epsilon_1}$. Also $\log Q/\log x\to\infty$. Indeed the distinct numbers $p-1$, $p\in\PP_1$, all divide $L''$, so $L''$ has at least $x^{1/2}$ divisors. Since every integer $q$ has at most $\exp(2\log q/\log\log q)$ divisors once $q$ is large, this gives $\log Q\ge\log L''\ge\frac14\log x\,\log\log L''$ \cite[Theorem~317]{hardywright}.

\begin{lemma}\label{lem:sumB}
If $\tilde s\ge\max(2k+s_2,\,4\varpi^{-1}\log x)$, then $\sum_{\chi\notin\Gamma}|S(\chi)/P|^{\tilde s}\le\frac18$.
\end{lemma}

\begin{proof}
Write $f_\chi=|S(\chi)|/P$, so that $f_\chi\le1-\varpi$ for $\chi\notin\Gamma$. By Lemma~\ref{lem:momB}, the characters with $f_\chi<t_0$ contribute at most $t_0^{\tilde s-2k}\sum_\chi f_\chi^{2k}\le t_0^{s_2}|G|k!/P^k$. Here $|G|\le Q$, and $k\log k\le k\log\log Q\le(\frac1\tau+o(1))\log Q$ because $\log\log Q\le\frac{1+o(1)}\tau\log x$. Also $k\log P\ge(1-2\epsilon_1)(\log Q-2\log5x)$. Hence $\log(|G|k!/P^k)\le(\frac1\tau+3\epsilon_1)\log Q+3\log x$, and the choice of $s_2$ makes the contribution at most $\frac1{16}$. By Lemma~\ref{lem:lvB} with $t=t_0$, at most $\pi_1/E_0\le x$ characters have $f_\chi\ge t_0$, and each of those not in $\Gamma$ contributes at most $(1-\varpi)^{\tilde s}\le x^{-4}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $e_\Gamma\le5/c$ be the exponent of $\Gamma$, and let $s$ be the least multiple of $e_\Gamma$ that is at least $\max(2k+s_2,4\varpi^{-1}\log x)+2$. The number of $s$-tuples from $\PP$ with product $b$ modulo $Q$ is
\[
\mathcal T=\frac1{|G|}\sum_{\chi\in\widehat G}\overline\chi(b)S(\chi)^s .
\]
For $\psi\in\Gamma$ we have $\psi(b)=1$ and $S(\psi)^s=\zeta_\psi^sP^s=P^s$, so Lemma~\ref{lem:sumB} gives $\mathcal T\ge\frac78|\Gamma|P^s/|G|$. The tuples with equal entries in two given places number $|G|^{-1}\sum_\chi\overline\chi(b)S(\chi^2)S(\chi)^{s-2}\le(|\Gamma|+\frac18)P^{s-1}/|G|$, again by Lemma~\ref{lem:sumB}. Since $s\le x^{O(\epsilon_1)}\log n$, we have $s^2\le P/4$, so some tuple $p_1,\dots,p_s$ has distinct entries. Let $N=m_0p_1\cdots p_s$.

Then $N\equiv1\pmod Q$, and $N$ is squarefree and composite. Every prime $q\mid N$ has $q-1\mid Q$: for $q\mid n$ because $q-1\mid\lambda(n)$, for the $\rho_i$ by construction, and for the $p_i$ because $p_i-1\mid L''$. By Korselt's criterion, $N$ is a Carmichael number divisible by $n$.

Finally, $s\le2k+s_2+e_\Gamma+2+4\varpi^{-1}\log x$, and $(e_\Gamma+2+4\varpi^{-1}\log x)\log5x=x^{O(\epsilon_1)}=o(\log n)$. Also $2k\log5x\le2\log Q$ and $s_2\log5x\le(\frac4\tau+\frac{40}{\tau^2}+20\epsilon_1+o(1))\log Q+o(\log n)$. Therefore
\[
\log N\le\log m_0+s\log5x\le\log n+\Big(2+\frac4\tau+\frac{40}{\tau^2}+o(1)\Big)\log Q+o(\log n)\le(3+\varepsilon)\log n
\]
for large $n$, using $\log Q\le\log n+o(\log n)$ and $\tau\ge100/\varepsilon$.
\end{proof}

\section*{Acknowledgements}
I thank Professor Samuel Wagstaff for posing the question of how large $c(n)$ can be, and for his guidance and many helpful discussions during this work.

\section*{Statement on the use of AI}
The proofs in this paper were developed with Claude (Anthropic), a large language model; the key ideas came mainly from the model. The text was drafted by the model and then revised by the author. The author has checked every argument and can explain each of them.

\end{document}